\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{sea}{RGB}{6,105,104}
\definecolor{warm}{RGB}{159,65,22}
\newcommand{\algstep}[2]{\par\noindent\hspace*{#1em}\begin{minipage}[t]{\dimexpr\linewidth-#1em\relax}#2\end{minipage}\par}
\usepackage{fancyhdr}
\definecolor{ink}{RGB}{24,52,85}
\definecolor{link}{RGB}{4,83,109}
\usepackage[colorlinks=true,citecolor=link,linkcolor=link,urlcolor=link,
  pdfdisplaydoctitle=true,pdfencoding=auto,bookmarksnumbered=true]{hyperref}
\newcommand{\papertitle}{A Deterministic PTAS for Bipartite Exact Matching Optimization}
\newcommand{\contributors}{Yuya Ryuzaki}
\hypersetup{pdftitle={\papertitle},pdfauthor={\contributors},
  pdfkeywords={Exact Matching, bipartite graphs, approximation schemes, perfect matchings}}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=4pt}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{plain}
\newcommand{\eps}{\varepsilon}
\newcommand{\opt}{\mathrm{OPT}}
\newcommand{\EM}{\textnormal{\textsc{EM-Opt}}}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\sub}[1]{\subsection{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\small\texttt{doi:#1}}}
\title{\papertitle}
\author{Yuya Ryuzaki}
\date{20 December 2026}
\newcommand{\lead}[1]{\par\addvspace{4.5pt}\noindent{\color{ink}\bfseries #1.}\enspace}
\begin{document}
\thispagestyle{plain}
\enlargethispage{6pt}
\begin{center}
{\LARGE\bfseries\color{ink}
 A Deterministic PTAS for Bipartite\\[3pt]
 Exact Matching Optimization\par}
\medskip{\large\contributors\par}
\smallskip{\small 20 December 2026\par}
\end{center}

\begin{abstract}
We give deterministic polynomial-time approximation schemes for two problems
on red--blue bipartite graphs. Among perfect matchings, we maximize the red
count under an upper bound or minimize it subject to a lower bound.
For any attainable $k$, we approximate it from a prescribed side with
additive error at most $\lfloor\eps k\rfloor$ in time
$(m+1)^{O(1/\eps^3)}\poly(n,\lambda)$, where $m$ counts edges, $n$ is the
size of either vertex class and $\lambda$ is the bit length of $\eps$.
When local search stalls, we split a block by guessing the few target
edges that cross a directed ball. For a quota, a single missing
red edge can cause a stall. We reconstruct a closed walk from selected
vertices of an unknown target cycle and transfer a cut back to that cycle
by counting boundary crossings.
\end{abstract}

\sect{Introduction}\label{sec:intro}
In \emph{Exact Matching} (EM), we seek a perfect matching with exactly
$k$ red edges in a graph with red and blue edges. We study two variants
that keep the matching perfect and respect a prescribed budget or quota.

\sub{Background and related work}\label{sec:background}
Papadimitriou and Yannakakis~\cite{PY} posed EM in 1982. In 1987,
Mulmuley, Vazirani and Vazirani~\cite{MVV} placed it in both
$\mathrm{RNC}$ and $\mathrm{RP}$ via a randomized parallel algorithm
with one-sided error. More than four decades after the problem was posed,
a deterministic polynomial-time algorithm remains elusive even for bipartite graphs.

EM is a benchmark for derandomization~\cite{EHW}.
In the bipartite case,
give each edge a distinct variable in the biadjacency matrix and multiply
each red entry by $z$. Distinct perfect matchings give distinct monomials
in the determinant, so the coefficient of $z^k$ is nonzero exactly for
yes-instances. Random evaluation of the edge variables and interpolation
in $z$ give a simple test. The conjecture $\mathrm{P}=\mathrm{BPP}$ would put EM
in $\mathrm{P}$. In fact, $\mathrm{P}=\mathrm{RP}$ would suffice.

El Maalouly and Steiner~\cite{ES} gave deterministic algorithms for
graphs of bounded independence number and bipartite graphs of bounded
bipartite independence number. El Maalouly, Steiner and Wulf~\cite{ESW}
obtained fixed-parameter tractability in the latter parameter.
El Maalouly, Haslebacher and Wulf~\cite{EHW} used local search on dense
graph classes. Goel~\cite{Goel} recently gave a deterministic
subexponential-time algorithm for general graphs.

For attainable $k$, Yuster~\cite{Yuster} finds a matching with $k$ red edges and at most
two unmatched vertices. Section~\ref{sec:gap} examines his two refinements.

Our starting point is \EM{}, introduced by D\"urr, El Maalouly and Wulf~\cite{DEW}.
For attainable $k$ in bipartite graphs, El Maalouly~\cite[Theorem~1]{El} found a
perfect matching with $k/2$ to $3k/2$ red edges, possibly over budget.
D\"urr et al.~\cite[Theorem~1]{DEW} gave a deterministic $3$-approximation respecting
the budget and suggested that guessing a constant number of edges might yield a PTAS~\cite[Section~4]{DEW}.

\vfill
{\color{ink}\hrule height 0.4pt}
\smallskip
{\small\noindent\textbf{Use of AI.}
\mbox{ChatGPT 6.3 Astra} investigated whether enumerating constant-size
sets of edges could yield a PTAS, as suggested by D\"urr, El Maalouly
and Wulf~\cite[Section~4]{DEW}. It developed the budget proof, analyzed the
running time and drafted the first manuscript. The original proof outline
was prepared in discussions with \mbox{Gemini 5 Hydrogen}, which also helped
shape the introduction. \emph{muse} helped with the original submission.
ChatGPT developed the quota extension and prepared this revision.\par}

\newpage
\sub{Problem formulation and main result}\label{sec:problem}
Let $G=(V,E)$ be a finite simple graph with edge coloring
$w:E\to\{0,1\}$, where $1$ is red and $0$ is blue.
Write $\mathcal P(G)$ for its perfect matchings and $w(M)=\sum_{e\in M}w(e)$
for the red count.

\begin{definition}[Exact Matching, EM]\label{def:em}
Given $G,w$ and an integer $k\ge0$, decide whether some
$M\in\mathcal P(G)$ satisfies $w(M)=k$. We call such a target $k$
\emph{attainable}.
\end{definition}

\begin{definition}[Budget and quota problems]\label{def:opt}
Given $G,w$ and a nonnegative integer $b$, the two problems ask for
a perfect matching attaining the respective optimum
\[
\begin{aligned}
 \opt_-(G,b)&=\max\{w(M): M\in\mathcal P(G),\ w(M)\le b\}
      &&\text{(budget, \EM)},\\
 \opt_+(G,b)&=\min\{w(M): M\in\mathcal P(G),\ w(M)\ge b\}
      &&\text{(quota)}.
\end{aligned}
\]
If the indicated set is empty, report infeasibility.
\end{definition}

We study bipartite graphs $G=(X,Y,E)$ with $|X|=|Y|=n$ and $|E|=m$.
We call vertices in $X$ \emph{left vertices} and those in $Y$ \emph{right vertices}.
For a target $k$ and accuracy $\eps$, put $H=\lfloor\eps k\rfloor$ and define
\begin{equation}\label{eq:window}
       \mathcal I_-=[k-H,k],\qquad \mathcal I_+=[k,k+H].
\end{equation}

\begin{theorem}\label{thm:target}
Given a bipartite graph $G=(X,Y,E)$, an integer $0\le k\le n$,
a rational $0<\eps<1$ and a choice of sign $\sigma\in\{-,+\}$,
a deterministic algorithm returns a perfect matching $N$ with
$w(N)\in\mathcal I_\sigma$ or reports failure. If $k$ is attainable,
it returns such a matching. Its running time is
$(m+1)^{O(1/\eps^3)}\poly(n,\lambda)$, where $\lambda$ is the bit length of $\eps$.
\end{theorem}

\begin{corollary}\label{cor:opt}
Both bipartite problems admit deterministic PTASs. For feasible inputs
the budget algorithm returns a feasible matching of weight at least
$(1-\eps)\opt_-$ and the quota algorithm one of weight at most
$(1+\eps)\opt_+$. Both detect infeasibility.
\end{corollary}
\begin{proof}
For a budget, try $k=\min\{b,n\},\ldots,0$ in decreasing order with sign $-$.
For a quota, try $k=b,\ldots,n$ in increasing order with sign $+$.
Return the first success. If feasible, the corresponding optimum is
attainable, so the successful target satisfies $k\ge\opt_-$ or $k\le\opt_+$,
respectively. The guarantees now follow from~\eqref{eq:window}.
Every success is feasible, so exhaustion certifies infeasibility.
\end{proof}

\paragraph{Parallel edges.}
The same results apply to bipartite multigraphs. Replace every edge $e$
by a path of length three with private internal vertices and weights
$w(e),0,0$ in order. A perfect matching takes either the two outer edges
or just the middle edge. This preserves perfect matchings bijectively
and preserves their red counts. The resulting simple bipartite graph has
$n+m$ vertices per side and $3m$ edges. Since $3m+1\le(m+1)^3$ and
$n+m+1\le(n+1)(m+1)$, the factor $(m+1)^{O(1/\eps^3)}$ absorbs the
extra polynomial dependence on $m$.

\paragraph{Why the direction matters.}
Swapping the colors turns the quota $b$ into a budget of $n-b$ blue
edges. A $(1-\eps)$-approximation for that budget guarantees only
\[
            w(N)\le\opt_+ + \eps(n-\opt_+).
\]
For $\opt_+\ll n$ this allows an error much larger than the optimum.
Our quota guarantee instead scales with $\opt_+$. Both algorithms
start at a minimum-red matching and move \emph{up} in red count.
The additional ingredient for quotas is a way to handle the last few
units of gain (Section~\ref{sec:quota}).

\newpage
\sub{Motivation for our approach}\label{sec:subset}
Unary Subset Sum embeds in bipartite EM. Give each positive item $a_i$ its own
cycle of length $4a_i$ with alternating colors. Its perfect matchings use $0$ or $2a_i$
red edges, so a subset sums to $s$ exactly when $2s$ is attainable. Vertex-disjoint
cycles give independent choices. In general, cycles alternating with respect to
a matching can share vertices and edges, so flipping one can rule out another.

For Subset Sum with binary inputs, Ibarra and Kim~\cite{IK} gave a fully polynomial-time
approximation scheme (FPTAS) based on dynamic programming. After a fixed prefix of items,
partial solutions of equal sum admit the same continuations. In EM, the red count alone does not
determine which exchanges are possible. A deterministic FPTAS for bipartite
\EM{} would decide bipartite EM in polynomial time. For $1\le k\le n$, setting
$b=k$ and $\eps=1/(k+1)$ forces the loss below one red edge.

A simpler PTAS for Subset Sum guesses the items above $\eps k$ in an optimal subset under budget
$k$ and packs small items greedily. In EM, we maintain one perfect matching
$M$ and greedily flip improving cycles that add at most $\eps k$ red edges.
Whenever $w(M)<w(T)=k$ for an unknown target $T$, the alternating cycles of $M\triangle T$ have positive
total gain. Even a flip outside this decomposition leaves a perfect matching that we can compare with $T$ anew. At a stall below the target interval, $M\triangle T$ must therefore
contain an improving cycle adding more than $\eps k$ red edges. Since $T$ has $k$
red edges, there are fewer than $1/\eps$ such cycles, yet one can have $\Theta(n)$ edges.
How can we handle such a large item without guessing all its edges? We branch
on a cut that splits the cycle and on the few target edges crossing it.

\sub{Proof outline}\label{sec:outline}
\lead{One search direction}
Start each node at a minimum-red perfect matching.
Below the target interval, gains of $1$ to $H$ are safe. Following El Maalouly (2023)~\cite{El}, we seek improving cycles that \emph{add} at most $H$ red edges. At a stall every improving cycle adds more.

\lead{Finding a cut}
Fix an unknown target $T$ of weight $k$.
At a budget stall the red count $R$ satisfies $k-R>H$.
Some cycle in the symmetric difference with $T$ has high gain per added red edge.
Two adjacent windows have well-separated median cumulative gains. A short return path
would give an improving closed walk forbidden by the stall.
We obtain a directed ball with many left endpoints of target red edges on each side.
Averaging over radii bounds the number of crossing target edges of both colors.

\lead{When one red edge is missing}
For quotas, $k-R$ can be one. We guess checkpoints on
an unknown improving cycle and join them by walks. A simple component of
small positive gain lets us continue. Otherwise a high-gain component gives a ball.
We count crossings of both the walk and the target to bound the number of
target red edges starting on each side.

\lead{Recursion}
We guess and fix the crossing target edges, then split the block.
Our potential sums the excess above a threshold in each block's target red count.
It bounds the depth by $O(1/\eps)$ even if $R$ falls at a restart.
We use one error allowance for the whole matching.

\medskip
\pdfbookmark[3]{Structure of the proof}{guide}
\noindent\textbf{Structure of the proof.}
Section~\ref{sec:walks} gives the common exchange test.
Section~\ref{sec:search} derives Theorem~\ref{thm:target} from the separator lemma (Lemma~\ref{lem:sep}, Section~\ref{sec:need}).

\smallskip
\noindent\textbf{Budget (Section~\ref{sec:cut}).}
Lemma~\ref{lem:geometry} applies directly to a target cycle.
Together with the crossing bound, it proves Lemma~\ref{lem:sep} in Section~\ref{sec:budgetproof}.

\noindent\textbf{Quota (Section~\ref{sec:quota}).}
Lemma~\ref{lem:geometry} applies to a cycle in the reconstructed walk.
Lemma~\ref{lem:transfer} transfers the lower bound to the target, proving Lemma~\ref{lem:sep} in Section~\ref{sec:quotaproof}.

\smallskip
\noindent Section~\ref{sec:examples} illustrates why blue edges matter and how a gain of one can escape detection.
Section~\ref{sec:discussion} discusses limitations and open problems.

\newpage
\sect{Exchanges and the two stopping rules}\label{sec:walks}

A search node has a fixed matching $F$ and a residual graph on all vertices
outside its endpoints. The residual graph is partitioned into \emph{blocks},
each with equally many vertices on the left and right. Every residual edge
lies in one block. A block may be disconnected. At the root $F$ is empty
and the entire graph forms one block.

Let $[L,L+H]=\mathcal I_\sigma$ throughout the search. Thus $L=k-H$
for a budget and $L=k$ for a quota. At each node find
a minimum-weight residual perfect matching $M$ by a polynomial-time
assignment algorithm~\cite{Kuhn}. Discard the node if there is no such
matching or if $R=w(F)+w(M)>L+H$. The empty residual graph has the
empty perfect matching. Return $F\cup M$ whenever $L\le R\le L+H$.
While $R<L$, we look for an exchange of gain between $1$ and $H$.

Regard $M$ as a bijection from the residual left vertices to the residual
right vertices. On the residual left vertices, form a directed graph
$D_M$ with an arc $i\to j$ for every residual edge $(i,M(j))$
with $i\ne j$. Give this arc the labels
\[
 a(i,j)=w(i,M(j)),\qquad b(i,j)=w(i,M(i)),\qquad
 g=a-b,\qquad c=a+b .
\]
We sum labels along walks with multiplicity. For each arc $i\to j$ of a simple
directed cycle $C$, match $i$ to $M(j)$ instead of $M(i)$. This preserves
a perfect matching, adding $a(C)$ red edges and removing $b(C)$.
The gain is $g(C)$. We use $c$ for distances in the cut construction.

\begin{lemma}\label{lem:closed}
In polynomial time we can find a simple directed cycle $C$ with
$a(C)\le H$ and $g(C)>0$, or certify that every directed closed walk $W$
in $D_M$ satisfies
\begin{equation}\label{eq:closed}
                    a(W)\le H\quad\Longrightarrow\quad g(W)\le 0 .
\end{equation}
\end{lemma}

\begin{proof}
Use the bounded-cycle method of El Maalouly~\cite[Proposition~11]{El},
charging each added red edge explicitly. Replace each vertex $i$ by states
$(i,h)$ for $0\le h\le H$. An arc $i\to j$ gives arcs
$(i,h)\to(j,h+a(i,j))$ of length $b(i,j)$ whenever both states exist.
For each vertex $s$ compute shortest paths from $(s,0)$ with these
nonnegative lengths. A violation of~\eqref{eq:closed} exists exactly when
some $(s,h)$ is reachable at distance less than $h$. Indeed, all prefixes
of a violating walk use at most $H$ additions. Conversely, a path to such
a state projects to a positive-gain closed walk with $h\ge1$ additions.
Even with zero-length cycles, a shortest path can be chosen simple
in the layered graph, with fewer than $n(H+1)$ arcs.
Splitting the projected walk at repeated vertices gives simple cycles whose gains
sum to a positive number. One has positive gain and, since $a\ge0$, uses
at most $h$ additions. There are $H+1\le n+1$ layers.
\end{proof}

\paragraph{Safe exchanges.}
At each iteration build $D_M$ for the current $M$ and apply
Lemma~\ref{lem:closed}. If it certifies~\eqref{eq:closed}, the budget search stalls. The quota search makes a further test
(Section~\ref{sec:quota}) that can find a simple cycle adding more than
$H$ red edges but gaining only $1$ to $H$. It stalls if that test also fails.
Every flip starts below $L$, ends at most at $L+H$ and increases $R$.
There are at most $k$ flips per node. At either kind of stall, $R<L$
and~\eqref{eq:closed} holds.

\paragraph{A gap of one.}
Take a single cycle of length $2k$, with $k\ge 2$ and $1\le H<k$.
Color one perfect matching entirely red and give the other $k-1$ red edges.
The latter is the unique minimum. Its only exchange adds $k$ red edges
and removes $k-1$. The budget test already accepts $k-1$. The quota
requires the exchange, yet~\eqref{eq:closed} holds. This is why we
distinguish the number of additions from the net gain.

\newpage
\sect{From a separator to two approximation schemes}\label{sec:search}
For $m<n$ report failure. For $k=0$ test for an all-blue perfect matching.
For $k>0$ set
\begin{equation}\label{eq:scales}
      p=\fl{H/8},\qquad \ell=\fl{p(H+1)/k}.
\end{equation}
If $\ell=0$, enumerate all matchings of $k$ red edges and test each for
completion using only blue edges. These base cases are exact. Otherwise
$1\le\ell\le p$, since $H+1\le k$, and $8p\le H<k$.
The minimum number of marks per side $\tau$ and the cap $J$ on crossings
in each direction are
\begin{equation}\label{eq:choice}
 (\tau,J)=\begin{cases}
    (p,\lfloor 2k/\ell\rfloor) & \text{for a budget},\\
    (\lceil p/2\rceil,\lfloor 4k/\ell\rfloor) & \text{for a quota}.
 \end{cases}
 \qquad D=\fl{k/\tau}.
\end{equation}
All these parameters are fixed throughout the search. The root has depth zero.

\sub{What the search needs from a cut}\label{sec:need}
For the analysis, fix a target perfect matching $T$ of weight $k$.
A node \emph{preserves} $T$ if $F\subseteq T$ and $T'=T\setminus F$ is
a residual perfect matching. Mark the left endpoint of each red edge of
$T'$. The algorithm knows neither $T$ nor the marks.

A cut $(P,U)$ chooses a block $P$ and a subset $U$ of its left vertices.
Set $V=M(U)$. The cut separates $U\cup V$ from the rest of $P$.
A crossing edge is \emph{outgoing} if its left endpoint lies in $U$
and \emph{incoming} if its right endpoint lies in $V$.

We use the following lemma to prove Theorem~\ref{thm:target} in this section.
Sections~\ref{sec:budgetproof} and~\ref{sec:quotaproof} prove the lemma for budgets and quotas, respectively.

\begin{lemma}[Separator]\label{lem:sep}\xdef\sepnumber{\thetheorem}
At a stalled node with $\ell\ge1$, one can deterministically list at most
$(n+1)^{O(1/\eps)}$ cuts in time $(n+1)^{O(1/\eps)}\poly(n,\lambda)$
without knowing $T$. For every preserved target $T$, some listed cut
$(P,U)$ has at least $\tau$ marked vertices of $P$ on each side, and
exactly $q$ outgoing and $q$ incoming edges of $T'$ for some $1\le q\le J$.
Both colors count.
\end{lemma}

\sub{Branching at a stalled node}\label{sec:branch}
For each listed cut and each $1\le q\le J$, guess a matching $Z$ with $q$ crossing edges in each direction. Fix its edges and remove their endpoints. Delete all remaining
crossing edges and split $P$ into the surviving parts of its two sides.
Each side loses $q$ left and $q$ right vertices and stays balanced.
Drop empty blocks and keep all other blocks unchanged.

\medskip\hrule\smallskip
\noindent\textbf{Algorithm 1}\quad \textsc{Visit}$(F,\mathcal B,h)$
\quad{\small (fixed matching, residual blocks with edges, depth)}\par
\noindent{\small\itshape If no base case in Section~\ref{sec:search} applies, start with
\textnormal{\textsc{Visit}}$(\varnothing,\{G\},0)$.}\par
\smallskip
{\small\setlength{\parindent}{0pt}\setlength{\parskip}{1.1pt}
\algstep{0}{Find a minimum-red residual perfect matching $M$. Fail if none exists.}
\algstep{0}{Set $R\gets w(F)+w(M)$. Fail if $R>L+H$.}
\algstep{0}{\textbf{while} $R<L$ \textbf{do}}
\algstep{1.5}{Build $D_M$ for the current $M$ and apply Lemma~\ref{lem:closed}.}
\algstep{1.5}{If no cycle was found and $\sigma=+$, run the test of Section~\ref{sec:test}.}
\algstep{1.5}{If no exchange was found, break.}
\algstep{1.5}{Flip the returned cycle and update $R$.}
\algstep{0}{If $R\ge L$, return $F\cup M$. If $h=D-1$, fail.}
\algstep{0}{\textbf{for} each cut of Section~\ref{sec:balls} and $q=1,\ldots,J$ \textbf{do}}
\algstep{1.5}{\textbf{for} each matching $Z$ of $q$ outgoing and $q$ incoming edges \textbf{do}}
\algstep{3}{Form $\mathcal B'$ by the split above. Call \textsc{Visit}$(F\cup Z,\mathcal B',h+1)$.}
\algstep{3}{If the call succeeds, return its result.}
\algstep{0}{Return failure.}}
\smallskip\hrule

\newpage
\sub{Correctness and recursion depth}\label{sec:progress}
Algorithm~1 makes all choices in fixed deterministic orders.
Every success is a perfect
matching of weight in $[L,L+H]$. We prove success for an attainable $k$
assuming Lemma~\ref{lem:sep}.

\paragraph{Preserving a target.}
Fix a witness $T$ of weight $k$. The root preserves it. At any preserving
node the minimum-weight test passes because $T'$ is a completion.
At a stall below the depth cap, take the cut of Lemma~\ref{lem:sep}.
The set $Z$ of \emph{all} crossing edges of $T'$ is a matching and is among
the guesses. Then $F\cup Z\subseteq T$, and $T'\setminus Z$ covers
exactly the surviving vertices. Each surviving edge of $T'$ lies within a block, so the child preserves~$T$.

The child starts afresh. Its minimum-red matching may decrease $R$ and
change the directed graph. If the child stalls, it establishes
\eqref{eq:closed} for its own matching before the next split.

\paragraph{Measuring progress.}
Let $k_P$ count the marks in block $P$. The potential
\[
           \Phi=\sum_P(k_P-\tau)_+,\qquad (x)_+=\max\{x,0\}
\]
depends on the witness, fixed edges and blocks. Changing $M$ leaves it
unchanged. Just before fixing $Z$, let $x,y$ be the mark counts on the two
sides of $P$, so $k_P=x+y$ and $x,y\ge\tau$. Each red edge of $Z$
removes its mark on the side of its left endpoint. The new counts
satisfy $x'\le x$ and $y'\le y$, with zero for an empty side. Hence
\[
\begin{aligned}
\Phi_{\rm before}-\Phi_{\rm after}
  &=x+y-\tau-(x'-\tau)_+-(y'-\tau)_+\\
  &\ge x+y-\tau-(x-\tau)-(y-\tau)=\tau .
\end{aligned}
\]

\paragraph{Why local search finishes.}
Initially $\Phi=k-\tau$. If the preserving branch reaches depth $D-1$,
then $\Phi\le k-D\tau<\tau$. A stall would give, by Lemma~\ref{lem:sep},
a block with at least $2\tau$ marks. Its contribution alone would be at
least $\tau$, a contradiction. Thus the branch succeeds by depth $D-1$.

\sub{Running time}\label{sec:time}
For $\eps k\ge8$ we have $p=\lfloor\eps k/8\rfloor\ge\eps k/16$
and $p(H+1)/k>\eps p$. Hence $\ell=0$ implies $k<16/\eps^2$, also true
if $\eps k<8$. The base cases take $(m+1)^{O(1/\eps^2)}\poly(n,\lambda)$
time. For $\ell\ge1$, we have $\eps k\ge8$ and
$\ell\ge p(H+1)/(2k)>\eps p/2$.
Thus $D\le32/\eps$ and $J\le128/\eps^2$.
All scales use integer arithmetic on $O(\lambda+\log(n+1))$ bits.

For each cut the number of edge sets tried is at most
$\sum_{i=0}^{\min\{m,2J\}}\binom mi\le(m+1)^{2J}$.
By Lemma~\ref{lem:sep} and $m\ge n$, the branching factor is
$(m+1)^{O(1/\eps^2)}$. The tree has at most $D$ levels and hence
$(m+1)^{O(1/\eps^3)}$ nodes. Work per node outside recursive calls is
polynomial for assignment and Lemma~\ref{lem:closed}, plus cut enumeration,
branch preparation and, for quotas, at most $k+1$ tests costing
$(n+1)^{O(1/\eps^3)}\poly(n,\lambda)$ each.
The tests create no children. Multiplying by the node count gives
$(m+1)^{O(1/\eps^3)}\poly(n,\lambda)$ in either case.

\lead{What remains to prove}
The depth bound uses only target preservation and the two cut properties.
It needs no lower bound on the gain of a \emph{target} cycle.
It remains to prove Lemma~\ref{lem:sep} for both variants and to justify the
additional quota test and its running time.

\newpage
\sect{Directed balls and the budget separator}\label{sec:cut}
Both cases use the same directed balls. Section~\ref{sec:boundary} bounds crossings,
Section~\ref{sec:median} separates red departures and Section~\ref{sec:budgetproof}
combines the two bounds for budgets.

\sub{Enumerating the cuts}\label{sec:balls}
Use $D_M$ with arc lengths $c=a+b$. For a block $P$ write $X_P$ for
its left vertices. For nonempty $S\subseteq X_P$ and any residual left
vertex $x$, let $d_S(x)$ be the minimum length of a directed path from
$S$ to $x$. Set $d_S(x)=+\infty$ if $x$ is unreachable, in particular
if $x\notin X_P$. Put
\[
     A=\ce{8p/\ell},\qquad U_r=\{x\in X_P:d_S(x)\le r\},\quad V_r=M(U_r).
\]
Enumerate all blocks $P$, all nonempty $S\subseteq X_P$ of size at most
$A$ and all integer radii $\ell\le r<2\ell$. List the cuts $(P,U_r)$.
By Section~\ref{sec:time}, $A\le\lceil16/\eps\rceil$. There are at most
$n$ blocks, $(n+1)^A$ choices of centers per block and $n$ radii.
Nonnegative lengths give polynomial time per distance computation.

\sub{Counting crossings with multiplicity}\label{sec:boundary}
Fix a preserved $T$. Each arc $i\to j$ stays in a single block since both $(i,M(j))$ and $(j,M(j))$ are residual edges. Both $M$ and $T'$ map each block's left vertices
bijectively onto its right vertices. Thus $\pi=M^{-1}\circ T'$ is a
permutation within blocks. Each nontrivial cycle of $\pi$ is a simple
directed cycle in $D_M$ because $(x,M(\pi(x)))=(x,T'(x))$.
Let $\mathcal T$ be the family of these cycles. We sum labels over families with multiplicity. Fixed points have zero
gain and never cross. In particular,
\begin{equation}\label{eq:targets}
 g(\mathcal T)=w(T')-w(M)=k-R,\qquad
 a(\mathcal T)\le k,\qquad c(\mathcal T)\le w(T')+w(M)\le 2k .
\end{equation}
The last inequality uses $R<L\le k$. The outgoing edges of $T'$ correspond
exactly to arcs of $\mathcal T$ leaving $U_r$, since $V_r=M(U_r)$.

For a family $\mathcal W$ of closed walks, let $q_r(\mathcal W)$ count
departures from $U_r$ with multiplicity. Each walk enters as often as it
leaves. Truncate distances at $2\ell$, writing
$\bar d(x)=\min\{d_S(x),2\ell\}$. This preserves all candidate balls.
Both endpoints of every arc outside $P$ have truncated distance $2\ell$,
so such arcs contribute zero. The directed triangle inequality gives
$(\bar d(y)-\bar d(x))_+\le c(x,y)$ even when $x$ is unreachable. Hence
\begin{equation}\label{eq:boundary}
\begin{aligned}
 \sum_{r=\ell}^{2\ell-1}q_r(\mathcal W)
 &=\sum_{(x,y)\in\mathcal W}\ \sum_{r=\ell}^{2\ell-1}
   \mathbf 1\{\bar d(x)\le r<\bar d(y)\}\\
 &\le \sum_{(x,y)\in\mathcal W}(\bar d(y)-\bar d(x))_+
 \le c(\mathcal W).
\end{aligned}
\end{equation}
All sums run over arc occurrences. In particular, a zero-length arc may
enter the ball, but the balance of crossings still accounts for it.

\sub{Separating red departures on a cycle}\label{sec:median}
A \emph{red departure} is an arc occurrence with $a=1$, counted at its tail.
\begin{lemma}\label{lem:geometry}
Assume~\eqref{eq:closed} and $\ell\ge1$. Let $C$ be a simple directed
cycle with $s=a(C)>0$ and $\gamma=g(C)\ge s(H+1)/k$.
In its block there is a nonempty center set $S$ of size at most $A$
such that, for every integer $\ell\le r<2\ell$, at least $p$ red
departures of $C$ have tails in $U_r$ and at least $p$ have tails outside it.
\end{lemma}

\newpage
\begin{proof}[Proof of Lemma~\ref{lem:geometry}]
We have $s>H$ by~\eqref{eq:closed}. List the tails of the red departures
in cyclic order as $x_0,\ldots,x_{s-1}$ and continue periodically.
Set $h_0=0$ and let $h_{i+1}-h_i$ be the gain from $x_i$ to $x_{i+1}$.
Each such segment adds exactly one red edge, at its start. Thus
$h_{i+s}=h_i+\gamma$ and, for a forward subpath $P_{ij}$ with $i<j<i+s$,
\begin{equation}\label{eq:path}
 a(P_{ij})=j-i,\quad g(P_{ij})=h_j-h_i,\quad c(P_{ij})=2(j-i)-(h_j-h_i).
\end{equation}
Let $\mu_i$ be the $p$-th smallest of $h_i,\ldots,h_{i+2p-1}$, counting
multiplicity. Since $\mu_{i+s}=\mu_i+\gamma$, cancellation gives
\[
 \sum_{i=0}^{s-1}(\mu_{i+2p}-\mu_i)=
 \sum_{i=0}^{2p-1}(\mu_{i+s}-\mu_i)=2p\gamma .
\]
For some $i$, $\mu_{i+2p}-\mu_i\ge 2p\gamma/s\ge2p(H+1)/k\ge2\ell$.
Choose $p$ indices $I$ of height at most $\mu_i$ in the first window
and $p$ indices $K$ of height at least $\mu_{i+2p}$ in the second.
There are enough by the choice of median, and $4p<s$ ensures distinct
vertices. For every $u\in I$ and $v\in K$, we have
\begin{equation}\label{eq:pairs}
     a(P_{uv})<4p,\qquad g(P_{uv})\ge2\ell,\qquad c(P_{uv})<8p .
\end{equation}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth, font=\small]
\fill[warm!8,rounded corners=3pt] (0,-.34) rectangle (5.93,.49);
\fill[sea!9,rounded corners=3pt] (6.07,-.34) rectangle (12,.49);
\draw[->,ink,semithick] (-.12,0)--(12.29,0);
\foreach \i in {0,...,15}{
  \pgfmathsetmacro{\xx}{.375+.75*\i}
  \fill[black!39] (\xx,0) circle(1.45pt);}
\foreach \i in {0,1,2,3}{\fill[warm] (.375+.75*\i,0) circle(2.9pt);}
\foreach \i in {11,12,13,14}{\fill[sea] (.375+.75*\i,0) circle(2.9pt);}
\foreach \i in {11,12,14}{\draw[sea,thick] (.375+.75*\i,0) circle(5.6pt);}
\draw[->,ink,semithick] (1.875,1.08) .. controls (3.6,1.85) and (8.4,1.85) .. (8.625,1.08);
\node[fill=white,text=ink,inner sep=1.5pt] at (5.9,1.64) {$g(P_{uv})\ge 2\ell$};
\node[above,warm] at (3,.44) {$[i,i+2p)$\quad $u\in I$};
\node[above,sea] at (9,.44) {$[i+2p,i+4p)$\quad $v\in K$};
\node[warm] at (3,-.66) {$d_S(x_u)\ge2\ell$\quad outside};
\node[sea] at (9,-.66) {$d_S(x_v)<\ell$\quad inside};
\end{tikzpicture}\par
\small\textbf{Figure 1.} The two windows in Section~\ref{sec:example} in forward order ($p=4$).
\\Colored dots show the selected groups. Rings show centers chosen from $K$.
\end{center}

No directed path $Q$ from $x_v$ back to $x_u$ has $c(Q)<2\ell$.
Otherwise $a(Q),b(Q)<2\ell$ and the closed walk $P_{uv}Q$ satisfies
\[
    a(P_{uv}Q)<4p+2\ell\le H,\qquad g(P_{uv}Q)\ge2\ell-b(Q)>0,
\]
contrary to~\eqref{eq:closed}. Intersections of the two paths are allowed.

Fix $u_0\in I$. For $v\in K$, the lengths $z_v=c(P_{u_0v})$ are
nondecreasing and lie in $[0,8p)$. Partition this interval into $A$
half-open intervals of width $\ell$, shortening the last if needed.
For each occupied interval put $x_t$ in $S$ for its first index $t\in K$.
For every $v$ represented by $t$ we have $t\le v$, so
\[
 d_S(x_v)\le c(P_{tv})=z_v-z_t<\ell
\]
with the empty path allowed. The return-path bound gives
$d_S(x_u)\ge2\ell$ for all $u\in I$, as required.
\end{proof}

\sub{Proof of Lemma~\sepnumber{} for budgets}\label{sec:budgetproof}
Fix a preserved target $T$ at a budget stall. By~\eqref{eq:targets}, the improving cycles
in $\mathcal T$ have total gain at least $k-R\ge H+1$ and add at most $k$
red edges. Hence some improving cycle $C\in\mathcal T$ satisfies $g(C)/a(C)\ge(H+1)/k$.

By the stall condition~\eqref{eq:closed}, we can apply Lemma~\ref{lem:geometry} to $C$.
Its center set is among those listed in Section~\ref{sec:balls}.
The red departures of $C$ start at distinct marks of $T'$ because $C$
is a simple target cycle. Each side therefore contains at least $p=\tau$
marks for every candidate radius.
As $C$ meets both sides, $q_r(\mathcal T)\ge1$.
By~\eqref{eq:targets} and~\eqref{eq:boundary}, the sum of these counts over the $\ell$
radii is at most $2k$. Thus some radius has
$q_r(\mathcal T)\le\lfloor 2k/\ell\rfloor=J$.
The same number of edges enter and leave, proving both claims.\qed

\newpage
\sect{Reaching a lower quota}\label{sec:quota}
For a quota, a stall only gives $k-R\ge1$. The density argument in
Section~\ref{sec:budgetproof} could lose a factor of $H+1$. Instead we
simulate an unknown improving target cycle by a closed walk. If a simple
component has small positive gain, we can flip it. Otherwise
it exposes a cycle of high gain. The key is to preserve enough information
to transfer a cut of this new cycle back to the target.

\sub{The additional exchange test}\label{sec:test}
Use the quota parameters $J=\lfloor4k/\ell\rfloor$ and
$\tau=\lceil p/2\rceil$. Set
\begin{equation}\label{eq:piece}
          d=1+\fl{p/(2J)},\qquad B=\ce{k/d}.
\end{equation}
Each piece starts with a red departure and has at most $d-1$ more.
We choose $d$ so that $(d-1)J\le p/2$. This will limit the error in
transferring the cut, including when $d=1$.

For each integer $s_0$ with $H<s_0\le k$, write it as the sum of
$t=\lceil s_0/d\rceil$ positive integers $d_1,\ldots,d_t$, all equal
to $d$ except possibly the last. Enumerate ordered lists of $t$ distinct
left vertices $y_1,\ldots,y_t$ within a single block. Set $y_{t+1}=y_1$.
Call these vertices \emph{checkpoints}. For each list do the following.
\begin{enumerate}
\item For each $j$ find a directed walk $W_j$ from $y_j$ to $y_{j+1}$
starting with a red departure, with $a(W_j)=d_j$, minimizing $b(W_j)$.
Skip the list if any piece is impossible.
\item Concatenate the pieces into $W$. Recursively split $W$ at repeated vertices
into simple directed cycles, using each arc occurrence once. If a component
$C$ has $1\le g(C)\le H$, return it for a flip. Otherwise continue.
\end{enumerate}
If all lists are exhausted, the test fails. Each piece uses the layered
graph of Lemma~\ref{lem:closed} with $d_j$ in place of $H$. Try each
possible red first arc $y_j\to z$ and a shortest path from $(z,1)$
to $(y_{j+1},d_j)$, charging the first arc as well. Choose a simple
shortest path for this suffix. It visits at most $nd_j$ states in layers
$1,\ldots,d_j$, so it has at most $nd_j-1$ arcs. Including the first
arc gives $|W_j|\le nd_j$. Thus even if pieces intersect or revisit
original vertices, the number of arc occurrences satisfies
\[
             |W|=\sum_{j=1}^t |W_j|\le n\sum_{j=1}^t d_j=ns_0\le n^2.
\]
Splitting $W$ into simple cycles therefore takes polynomial time.

Since $d>p/(2J)$, we have
\[
        B\le 1+2Jk/p=O(1/\eps^3).
\]
The number of lists per value of $s_0$ is at most $(n+1)^B$ and each
requires polynomial work. A list leads only to a test, never to a
recursive call. We need no general algorithm for finding a simple
cycle subject to a prescribed interval of net gains.

\sub{What a failed test gives}\label{sec:simulation}
At a quota stall preserving $T$, equation~\eqref{eq:targets} gives a
cycle $C_0\in\mathcal T$ of positive gain. Set $s_0=a(C_0)$, so
$H<s_0\le k$ by~\eqref{eq:closed}. Starting at a red departure, group
the successive red departures of $C_0$ into runs of sizes $d_1,\ldots,d_t$.
Their first tails form a list of distinct checkpoints in one block. Each piece $P_j$ of $C_0$ runs from $y_j$ to $y_{j+1}$ and excludes the departure from $y_{j+1}$.

The test considered this list. Each $P_j$ was feasible, so
$a(W_j)=a(P_j)$ and $b(W_j)\le b(P_j)$. Summing gives
\begin{equation}\label{eq:walk}
    a(W)=s_0\le k,\qquad g(W)\ge g(C_0)>0,\qquad c(W)<2k .
\end{equation}

\newpage
\noindent The component gains sum to $g(W)>0$. Thus some simple component $C$ in the tested decomposition has positive gain. Since the test failed, $g(C)\ge H+1$. As $a(C)\le a(W)\le k$,
Lemma~\ref{lem:geometry} gives a center set for which, at every candidate
radius, each side has at least $p$ red departures of $C$ and hence of
$W$, counted with multiplicity. They need not be target edges.

\sub{Transferring the cut to the target}\label{sec:transfer}
For a set $E_0$ of left vertices, let $a_{E_0}(Q)$ count
red departures of a walk $Q$ whose tails lie in $E_0$. Write
$\operatorname{in}_{E_0}(Q)$ and $\operatorname{out}_{E_0}(Q)$ for the numbers
of times $Q$ enters and leaves $E_0$, including repetitions.

\begin{lemma}[Transfer]\label{lem:transfer}
For every such $E_0$, the two walks above satisfy
\begin{equation}\label{eq:transfer}
 a_{E_0}(W)\le a_{E_0}(C_0)+(d-1)
   \bigl(\operatorname{in}_{E_0}(W)+\operatorname{out}_{E_0}(C_0)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
The first arcs of $W_j$ and $P_j$ are red and have the same tail $y_j$.
Their heads may differ. Each first arc contributes exactly
$\mathbf 1\{y_j\in E_0\}$ to its piece's count. Each piece has $d_j-1$
further red departures, so the counts differ by at most $d_j-1\le d-1$.
Suppose $W_j$ has strictly more red departures in $E_0$. If $y_j$ is
outside $E_0$, then $W_j$ must enter $E_0$. If $y_j$ is inside $E_0$,
then $P_j$ must leave it, since otherwise all $d_j$ would count.
In either case the positive excess is paid for by a crossing of this
piece. Summing over pieces gives~\eqref{eq:transfer}.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\fill[sea!8,rounded corners=3pt] (3.25,-1.05) rectangle (11.23,1.02);
\draw[dashed,sea] (3.25,-1.05)--(3.25,1.02);
\node[sea,anchor=west] at (3.42,.76) {inside $E_0$};
\node[anchor=east] at (3.08,.76) {outside};
\node[ink] at (-.57,0) {$y_j$};
\node[ink,anchor=west] at (11.18,0) {$y_{j+1}$};
\draw[->,ink,thick,shorten >=1.8pt] (0,0)--(1.25,.37);
\draw[->,ink,thick,shorten >=3pt] (0,0)--(.9,-.48);
\draw[->,ink,thick] (1.25,.37)--(4.38,.37)--(6.4,.37)--(8.1,.37)--(10.95,.03);
\draw[->,ink,thick] (.9,-.48)--(1.82,-.48)--(2.75,-.48)--(7.5,-.48)--(10.95,-.03);
\foreach \x/\y in {0/0,4.38/.37,6.4/.37,8.1/.37,.9/-.48,1.82/-.48,7.5/-.48}
  \fill[warm] (\x,\y) circle(2.7pt);
\foreach \x/\y in {1.25/.37,2.75/-.48} \fill[ink] (\x,\y) circle(1.4pt);
\fill[ink] (11,0) circle(2pt);
\node[sea] at (8.6,.76) {$W_j$\quad three inside};
\node[sea] at (8.6,-.82) {$P_j$\quad one inside};
\end{tikzpicture}\par
\small\textbf{Figure 2.} Large dots mark the tails of four red departures on each piece.
The first arcs have the same tail $y_j$ and different heads. The entry of $W_j$ into
$E_0$ accounts for its two extra red departures there.
\end{center}

\sub{Proof of Lemma~\sepnumber{} for quotas}\label{sec:quotaproof}
Fix a preserved $T$. Section~\ref{sec:simulation} gives centers from the list in Section~\ref{sec:balls}. Apply~\eqref{eq:boundary} to $\mathcal T$
and to the single walk $W$ with the \emph{same} radii. By~\eqref{eq:targets}
and~\eqref{eq:walk},
\[
  \sum_{r=\ell}^{2\ell-1}\bigl(q_r(\mathcal T)+q_r(W)\bigr)\le4k .
\]
By averaging, choose a radius with $q_r(\mathcal T)+q_r(W)\le J$.
For either $E_0=U_r$ or $E_0=X_P\setminus U_r$, balance on closed
walks gives $\operatorname{in}_{E_0}(W)=q_r(W)$ and
$\operatorname{out}_{E_0}(C_0)=q_r(C_0)\le q_r(\mathcal T)$.
Lemma~\ref{lem:transfer} yields
\[
        a_{E_0}(C_0)\ge p-(d-1)J\ge p/2 .
\]
These are distinct marks because $C_0$ is a simple target cycle. Each side
therefore has at least $\tau=\lceil p/2\rceil$ marks. The same $C_0$
meets both sides, so $1\le q_r(\mathcal T)\le J$, with as many entries as exits.
This proves Lemma~\ref{lem:sep} for quotas. Together with Sections~\ref{sec:search}
and~\ref{sec:budgetproof}, this completes the proof of Theorem~\ref{thm:target}.\qed

\lead{Why checkpoints are enough}
The algorithm need not identify the target list,
recover $T$ or find the cycle used in the proof. A failed test rules out a
component of gain in $[1,H]$ in every tested decomposition, including the
one for each preserved $T$. All targets share one family of candidate balls.
Testing walks separately from branching on cuts keeps the two contributions
to the exponent additive.

\newpage
\sect{Two examples}\label{sec:examples}
\sub{A blue crossing edge}\label{sec:example}

Label each vertex class from $0$ to $48$. Take blue edges $(i,i)$,
red edges $(i,i+1)$ for $0\le i<48$, and the blue edge $(48,0)$.
In the budget case, for $k=48$ and $\eps=2/3$ we have $H=32$, $p=4$, $\ell=2$.
The diagonal matching stalls because the unique nontrivial directed
cycle adds $48$ red edges. Let $T$ be the cyclic shift.

The marked vertices are $0,\ldots,47$. Every segment, including
$47\to48\to0$, has gain one, so $h_i=i$ even across the wraparound.
We use windows starting at $37$ and $45$.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Window & Vertices in cycle order & Lower median & Selected vertices\\
\midrule
Earlier & $37,38,\ldots,44$ & $40$ & $37,38,39,40$\\
Later   & $45,46,47,0,1,2,3,4$ & $48$ & $0,1,2,3$\\
\bottomrule
\end{tabular}
\end{center}
\noindent The selected vertices of the later window are at forward lengths
$11,12,13,14$ from vertex $37$. Grouping these lengths into intervals
of width two starting at zero gives $S=\{0,1,3\}$. At radius two,
$U_2$ and $V_2$ each have labels $0,\ldots,5$. Classifying the edges
of $T$ by their endpoints reveals the two crossing edges off the diagonal.

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lcc@{}}
\toprule
 & Right $0,\ldots,5$ & Right $6,\ldots,48$\\
\midrule
Left $0,\ldots,5$ & $5$ red edges & Red edge $(5,6)$\\
Left $6,\ldots,48$ & Blue edge $(48,0)$ & $42$ red edges\\
\bottomrule
\end{tabular}
\end{center}
\noindent Fixing only $(5,6)$ and deleting the remaining crossing edges would
leave five left and six right vertices in $U_2\cup V_2$. Fixing both
$(5,6)$ and $(48,0)$ keeps each side balanced. The residual
matching is then unique, giving total weight $48$ including the fixed edges.

\sub{A gain of one that reconstruction can miss}\label{sec:miss}
In the quota case, even the additional test can stall when a gain of
one is available. Set $k=64{,}000$ and $\eps=1/5$. Then
\[
 H=12{,}800,\quad p=1{,}600,\quad\ell=320,\quad J=800,\quad d=2.
\]
Use $k$ cyclic positions, each with two labels $x_i,z_i$, on both
sides of the bipartite graph. The diagonal matching $M$ is red on
the $x_i$ except $x_0$, and blue elsewhere. All off-diagonal edges are red. In $D_M$ they give precisely the arcs
\[
  x_i\to x_{i+1},\qquad x_i\to z_{i+1},\qquad z_i\to x_{i+1}
  \qquad (i\bmod k).
\]
Every cycle goes around at least once and has positive gain, since
neither label at position zero pays a removal. Thus $M$ is the unique
minimum, of weight $k-1$. The cycle through the $x_i$ alone gains one
and attains $k$. No cycle adds at most $H$ red edges.

Every successfully reconstructed closed walk has exactly $k$ arcs,
since each adds one red edge and the length must be a positive multiple
of $k$ at most $k$. It is simple, with $t=k/2$ checkpoints two positions
apart. If $u$ checkpoints are $z$-labels, at least $t-2u$ pieces have
two $x$-endpoints. Each such piece can use a $z$-label in the middle. The cost at its start is fixed, so every minimizing choice pays zero in the middle. The $u$ checkpoints
also pay zero. The gain is therefore at least
\[
         u+\max\{0,t-2u\}\ge t/2=k/4>H .
\]
The test fails on every list. Lemma~\ref{lem:sep} still supplies a cut.

\newpage
\sect{Open problems and discussion}\label{sec:discussion}

\sub{Where the cubic exponent comes from}\label{sec:expo}
A first question is whether the exponent of $m+1$ can be reduced to
$O(1/\eps^2)$. The centers already cost just $O(1/\eps^2)$ in the exponent
over an entire branch. The larger cost comes from guessing $O(1/\eps^2)$
crossing edges at each of $O(1/\eps)$ splits. For quotas the additional
test has its own cubic cost. Its checkpoint count scales as
$O(1+Jk/p)$. One possible route is to reduce $J$ to $O(1/\eps)$ while retaining
$\Omega(\eps k)$ marks per side. This would require a stronger bound
for the target in Section~\ref{sec:budgetproof} and for the target and walk
\emph{jointly} in Section~\ref{sec:quotaproof}, with an equally small cut
family. It would reduce both the branching cost and the checkpoint count. The present averaging argument gives only $O(1/\eps^2)$.

\paragraph{Choice of constants.}
We chose $p=\lfloor H/8\rfloor$ for simplicity. For instance, with
$\alpha=(H+1)/k$ we can instead take
\[
 p=\fl{H/(4+2\alpha)},\qquad \ell=\fl{\alpha p}.
\]
Indeed, $4p+2\ell\le H$ is enough for the return-path argument, and
$4p<s$ still follows from $s>H$. The bounds of Section~\ref{sec:time}
continue to hold since $p$ has only increased. This changes constants
while leaving the cubic dependence in our analysis.

\paragraph{Beyond a PTAS.}
Can either variant be solved deterministically in $f(1/\eps)\poly(n,m,\lambda)$ time?
Such an efficient PTAS (EPTAS) would give a deterministic fixed-parameter algorithm for
bipartite EM parameterized by $k$. Take $b=k$ and $\eps=1/(k+1)$ for
$k\ge1$. On an attainable target the approximation would have to return
exactly $k$, in either direction. An FPTAS would even give a deterministic
polynomial-time algorithm for bipartite EM, since $k\le n$.

\sub{A barrier outside bipartite graphs}\label{sec:general}
The proof of Lemma~\ref{lem:closed} uses a particular feature of the
bipartition. Contracting matched pairs gives a consistent direction in
which to follow an exchange. Every simple directed cycle then lifts to
an alternating cycle. In a general graph a profitable alternating
closed walk can exist even when the perfect matching is unique.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\coordinate (a) at (-1,0);\coordinate (d) at (1,0);
\coordinate (b) at (-2.7,.8);\coordinate (c) at (-2.7,-.8);
\coordinate (e) at (2.7,.8);\coordinate (f) at (2.7,-.8);
\draw[ink,line width=1.65pt] (b)--(c) (a)--(d) (e)--(f);
\draw[warm,thick,dashed] (b)--(a)--(c) (e)--(d)--(f);
\foreach \v in {a,b,c,d,e,f} \fill[black] (\v) circle(2.1pt);
\foreach \v in {a,b,d,e} \node[above] at (\v) {$\v$};
\foreach \v in {c,f} \node[below] at (\v) {$\v$};
\end{tikzpicture}\par
\small\textbf{Figure 3.} Solid blue edges form the only perfect matching.
Dashed red edges join vertices within the two triangles.
\end{center}
The bridge $ad$ must be used, since both triangles have odd order.
This forces $bc$ and $ef$. Yet the alternating walk
\[
                a,b,c,a,d,e,f,d,a
\]
would add four red edges and remove no red edges if counted with
multiplicity. It uses $ad$ twice and cannot be flipped or decomposed
into improving alternating cycles. Thus a direct replacement of the
directed walks by alternating walks fails already in the local test.

\newpage
\sub{What two perfect matchings can miss}\label{sec:gap}

For $k\ge1$, label each side from $1$ to $k+2$. Take blue edges $(i,i)$,
a red cyclic shift $i\mapsto i+1$ with wraparound, and one extra blue
edge $(k+1,1)$. The all-blue and all-red perfect matchings are unique.
Their union is a single cycle, so a perfect matching in it has $0$ or $k+2$ red edges.
Yet $k$ is attainable. Use the first $k$ shift edges, the
extra blue edge and the diagonal edge $(k+2,k+2)$.

Both refinements proposed by Yuster~\cite[end of Section~2]{Yuster} can fail here.
With one cycle, reordering cannot help.
In the cycle step of Lemma~2.2 of that paper, delete left vertex $k+2$.
On the resulting path we may take $(1,1)$ and the $k$ shift edges from left
vertices $2,\ldots,k+1$. This gives the required red count with one edge missing.
Blue completion can fail even if we rearrange the blue edges. The only blue
neighbor of left vertex $k+2$ is right vertex $k+2$, already covered by a red edge.

\sub{Why the crossing edges are hard to compress}\label{sec:identities}

\paragraph{Why counts suffice for Subset Sum.}
Partition $(\eps k,k]$ into $O(1/\eps^2)$ intervals of width at most
$\eps^2 k$. Guess the counts of large items in an optimal subset,
take the smallest items in each interval and fill greedily with small
items. If there are $t$ large items, replacement costs at most
$t\eps^2 k\le\eps\,\opt$, since $t\eps k\le\opt$. If a small item
fails to fit, the sum already exceeds $(1-\eps)k$. This is an EPTAS
because $t\le1/\eps$ bounds the guesses in terms of $\eps$ alone.

\paragraph{Why endpoints matter for matchings.}
Do counts by color and direction suffice for crossing edges? Label both
sides $1,2,3$. Take blue edges $(i,i)$, $(2,1)$ and $(3,1)$ and red
edges $(1,2)$ and $(1,3)$. Separate the two vertices labeled $1$ from
the rest. Fixing $(1,2)$ and $(2,1)$ leaves $(3,3)$ as a completion.
Fixing $(1,2)$ and $(3,1)$ leaves the nonadjacent left vertex $2$ and
right vertex $3$. Each edge individually belongs to a perfect matching.

The counts agree, yet only one choice extends to a perfect matching.
Could a flow or minimum-cost matching subroutine recover compatible endpoints from a bounded number of types?

\sub{Toward efficient approximation schemes}\label{sec:directions}
The crossing-edge example suggests two further questions beyond
compressing the guesses. We phrase them for budgets.

\paragraph{Changing the witness.}
Could a small family of cuts preserve a nearby completion at each split?
If the depth stays at most $c/\eps$, losing at most $\eps^2 k/(2c)$ per
split would consume just half the error allowance. One would need to
control the potential as the witness changes and respect the hard bound.

\paragraph{A fractional cycle.}
Maximize the red count over the bipartite perfect matching polytope
subject to a budget $k$. If an optimal vertex is fractional, it lies
on the budget hyperplane in the relative interior of an original edge.
A single hyperplane cannot isolate a point inside a face of dimension
at least two. The endpoints straddle $k$ and differ on one alternating
cycle~\cite{Ito}. If the gap is at most $\eps k$, the lower endpoint suffices.

The example in Section~\ref{sec:gap} has \emph{both} integral and fractional
optima. The all-red and all-blue matchings are adjacent. Taking weight
$k/(k+2)$ on the former and the rest on the latter gives an optimal
fractional vertex. Its feasible endpoint has weight zero, while attaining
$k$ requires the extra blue edge. Can that fractional cycle nevertheless
guide a search for cuts preserving alternatives outside its support?

\newpage
\begingroup\raggedright
\pdfbookmark[1]{References}{references}

\endgroup
\end{document}